\documentclass[11pt,a4paper,reqno,oneside]{amsart}
\usepackage[width=158mm,height=242mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,tikz,etoolbox}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{blueink}{HTML}{174965}
\definecolor{curvegreen}{HTML}{007464}
\definecolor{rust}{HTML}{A04426}
\usepackage[colorlinks=true,citecolor=blueink,linkcolor=blueink,urlcolor=blueink,
  pdfauthor={Marco Barchiesi and Carlo Mantegazza},
  pdftitle={Quasiconvexity and polyconvexity of homogeneous isotropic integrands in the plane}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathbb R^{2\times2}}
\newcommand{\T}{\mathbb T^2}
\newcommand{\SO}{\mathrm{SO}(2)}
\newcommand{\op}{\mathrm{op}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\allowdisplaybreaks[1]
\title[Homogeneous isotropic integrands in the plane]{Quasiconvexity and polyconvexity of\\
homogeneous isotropic integrands in the plane}

\author[M. Barchiesi]{Marco Barchiesi}
\address[Marco Barchiesi]{
Dipartimento di Matematica, Informatica e Geoscienze,
Universit\`a degli Studi di~Trieste, Via Weiss 2 -- 34128 Trieste, Italy}
\email{barchies@gmail.com}

\author[C. Mantegazza]{Carlo Mantegazza}
\address[Carlo Mantegazza]{Department of Mathematics and Applications ``Renato Caccioppoli'', Universit\`a di Napoli Federico II, Italy}
\email{carlo.mantegazza@unina.it}

\date{December 18, 2026}

\newcommand{\preabstractsize}{\Small}
\newcommand{\preabstractmargin}{3pc}
\makeatletter
\newbox\preabstractbox
\newenvironment{preabstract}[1]{%
\global\setbox\preabstractbox=\vtop\bgroup
\normalfont\preabstractsize
\list{}{\labelwidth\z@
\leftmargin\preabstractmargin \rightmargin\leftmargin
\listparindent\normalparindent \itemindent\z@
\parsep\z@ \@plus\p@
}%
\ifblank{#1}{\item[]}{\item[\hskip\labelsep\scshape#1.]}%
}{%
\endlist\egroup
\ifx\@setabstract\relax\@setabstracta\fi}
\pretocmd{\@setabstracta}{%
\ifvoid\preabstractbox\else
\skip@20\p@ \advance\skip@-\lastskip
\advance\skip@-\baselineskip \vskip\skip@
\box\preabstractbox
\prevdepth\z@
\fi}{}{}
\makeatother

\begin{document}

\begin{preabstract}{AI statement}
The proofs were developed and drafted by ChatGPT 6.3 Astra (OpenAI)
and Claude Fable 5.2 (Anthropic) without significant human contribution.
\end{preabstract}

\begin{abstract}
Let $p>1$. Every real-valued, positively $p$-homogeneous rank-one
convex function on $\M$ invariant under left and right rotations is
quasiconvex at every matrix. For $p>2$, such a function is polyconvex
if and only if it is nonnegative. For $p=2$, it is always polyconvex.
These two polyconvexity results answer Question~1.7 of Guerra and
Kristensen. For $1<p<2$, polyconvexity is equivalent to convexity.
A mixed rank-one variation yields two support constructions.
For $p>2$, an explicit projection selects the determinant coefficient
of a global minorant of the positive part for each interior subgradient
of the one-dimensional profile. To prove quasiconvexity, we construct
lower supports of the integrand itself without any sign restriction.
For $p\ne2$ we use the quasiconvexity of the Burkholder--\v Sver\'ak
integrand, proved by Agazzi et al. We include a proof of their
inequality.
\end{abstract}
\maketitle

\section{Introduction}

We consider real-valued functions $F$ on $\M$. Throughout the paper
\emph{isotropy} and \emph{positive $p$-homogeneity} mean, respectively,
\begin{equation}\label{assumptions}
 F(UAV)=F(A)\quad(U,V\in\SO),\qquad F(\rho A)=\rho^p F(A)\quad(\rho>0).
\end{equation}
In particular the values at matrices of opposite orientation can differ.
Rank-one convexity means convexity on every affine line of rank-one
direction. We use the periodic formulation of quasiconvexity on the
unit torus $\T=\R^2/\mathbb Z^2$,
\begin{equation}\label{qc}
 F(A)\le \int_{\T} F(A+D\varphi(x))\dd x
 \qquad\big(A\in\M,\ \varphi\in C^\infty(\T,\R^2)\big).
\end{equation}
Polyconvexity means that $F(A)=G(A,\det A)$ for a finite convex
function $G$ on $\M\times\R$. In fact, any convex representative
finite on the determinant graph is finite everywhere, as we recall
in Section~\ref{sec:poly}.

\begin{theorem}\label{main}
Let $p>1$ and let $F:\M\to\R$ be continuous and satisfy
\eqref{assumptions}. Then $F$ is quasiconvex if and only if it is
rank-one convex.
\end{theorem}

\begin{theorem}\label{poly}
Let $F$ satisfy the assumptions of Theorem~\ref{main} and be rank-one
convex. Then the following statements hold.
\begin{enumerate}
\item[(i)] If $p>2$, then $F$ is polyconvex if and only if $F\ge0$.
\item[(ii)] If $p=2$, then $F$ is polyconvex.
\item[(iii)] If $1<p<2$, then $F$ is polyconvex if and only if it is convex.
\end{enumerate}
\end{theorem}

In particular the positive part of every such $F$ is polyconvex for
$p\ge2$, since taking the positive part preserves rank-one convexity
and both symmetries in \eqref{assumptions}.

\subsection{Background}
Morrey's question \cite{Morrey,MorreyBook} asks whether rank-one
convexity implies quasiconvexity. The general question remains open
for $2\times2$ matrices \cite{Ca}. Theorem~\ref{main} gives an
affirmative answer under \eqref{assumptions}, without any sign
restriction. At $p=1$, Dacorogna proved that rank-one convexity in
this class implies convexity \cite[Theorem~5.55(ii)]{Da}.

For nonnegative integrands satisfying \eqref{assumptions}, Guerra and
Kristensen \cite[Theorem~1.2]{GK} proved that rank-one convexity implies
quasiconvexity at the matrices in $\R\,\mathrm O(2)$. For $1<p<2$ their
argument assumed quasiconvexity of the Burkholder integrand $B_p$
of Remark~\ref{rem:origin}. Agazzi et al.~\cite[Corollary~2]{Ag} have
since proved this property. For $p\ge2$, Guerra and Kristensen proved
polyconvexity at the same matrices \cite[Theorem~1.3]{GK} and global
polyconvexity of the positive part of $B_p$
\cite[Proposition~1.6]{GK}. They asked whether polyconvexity holds
at every matrix for the whole nonnegative class
\cite[Question~1.7]{GK}.

Theorem~\ref{poly} answers this question. The main step is the
sufficiency of nonnegativity in part~(i). Necessity in~(i) and the
equivalence in~(iii) follow from classical growth bounds for
polyconvex functions \cite[Corollary~5.9]{Da} independently of
isotropy. We give the short scaling argument. At $p=2$,
monotonicity at fixed determinant \cite[Proposition~3.3]{GK}
leads directly to formula~\eqref{quadraticrep}.

Cassese's Conjecture~1 \cite{Ca} concerns $p$-homogeneous rank-one
convex functions on $\R^{d\times d}$, $p>1$, invariant under left
and right rotations. It asserts quasiconvexity at the origin. In dimension two this follows
from \cite[Theorem~4.2]{GK} and \cite[Corollary~2]{Ag}, as explained in
Remark~\ref{rem:origin}. Theorem~\ref{main} gives quasiconvexity at
every matrix.

In other dimensions counterexamples to Morrey's implication include
those of \v Sver\'ak \cite{Sv92} in dimension $3\times2$ and Agazzi,
Bruno, Guerra and Pasqualotto \cite{ABGP} in dimension $2\times4$.
Cassese \cite{Ca} constructed homogeneous counterexamples of every
degree $p>1$ on $\R^{2\times m}$ for $m$ sufficiently large, and a
quartic polynomial counterexample for $m=3$. Conti, Dolzmann and Dondl \cite{CDD}
gave a frame-indifferent counterexample in dimension $3\times3$.

\subsection{An example}
For the Dacorogna--Marcellini energy \cite[Theorem~5.51]{Da},
Bruno and Pasqualotto \cite[Theorem~1]{BP} proved by heat flow that
the sharp threshold for quasiconvexity is $|\gamma|\le 2/\sqrt3$.
They also showed that rank-one convexity and quasiconvexity coincide
for all planar isotropic homogeneous quartic polynomials
\cite[Theorem~2]{BP}. The energy corresponds to $p=4$ in the family
\begin{equation}\label{family}
 F_{\gamma,p}(A)=|A|^{p-2}\big(|A|^2-2\gamma\det A\big),\qquad
 F_{\gamma,p}(0)=0,\qquad \gamma\in\R,
\end{equation}
where $|\cdot|$ denotes the Frobenius norm. For every $p>1$,
Theorem~\ref{main} identifies the quasiconvexity range of
\eqref{family} in $\gamma$ with its rank-one convexity range.
For $p>2$, Theorem~\ref{poly} gives the intersection of this range
with $[-1,1]$ as the polyconvexity range, since $2|\det A|\le |A|^2$
with equality at $A=\diag(1,\pm1)$.
Nonnegativity alone does not ensure rank-one convexity in this
family. For instance, $F_{1,6}\ge0$, yet
\[
 \left.\frac{\mathrm{d}^2}{\mathrm{d}x^2}
 F_{1,6}(\diag(x,\sqrt3))\right|_{x=1}
 =\left.\frac{\mathrm{d}^2}{\mathrm{d}x^2}
 \big[(x^2+3)^2(x-\sqrt3)^2\big]\right|_{x=1}=192-112\sqrt3<0 .
\]

\subsection{Two uses of the same rank-one variation}
Let $u\ge |v|$ be the signed singular values of $A$, with $uv=\det A$.
For $u>0$ write $F(A)=u^pg(v/u)$. A tangent to the convex profile $g$
gives a homogeneous lower bound at every scale. Even for a convex
integrand this bound can fail to be rank-one convex, as
Example~\ref{worked} shows. When the tangent fails the test
\eqref{test}, we subtract a multiple of the determinant from $F$
so that the derivative in the anticonformal modulus $t=(u-v)/2$
vanishes at the contact point. A mixed rank-one variation then
controls the full two-variable Hessian of the corrected integrand
there (Lemma~\ref{hessian}).

For $p>2$, Proposition~\ref{projected} selects a determinant
coefficient by the projection formula~\eqref{projectioncoef}.
For each prescribed interior subgradient of $g$, this gives a global
polyconvex minorant of $F_+=\max\{F,0\}$, with contact wherever the
prescribed base value is nonnegative. When the projection moves
the coefficient, Lemma~\ref{convexextension} constructs a convex
extension in the variables $u+v$ and $uv$, after reflection if
necessary. Sections~\ref{sec:local} and~\ref{sec:poly} give a
self-contained proof of Theorem~\ref{poly}.

To prove quasiconvexity we need lower supports of $F$ itself, also
at negative values. In the case of a failed tangent test we use
a second tangent, which gives a Burkholder integrand $B$. We compare
an affine function $N$ of $u+v$ and $uv$ with the integrand obtained
by continuing the profile along the second tangent. Minimizing the
difference at each fixed $u$ reduces the comparison to one variable.
The Hessian test excludes an interior maximum between the two roots
of $N_v-B_v$. At the larger root $R$ we join $N$ to $B$ shifted
down by a constant. This gives the second of the two support formulas in
Theorem~\ref{support}. Section~\ref{sec:cutoff} gives the construction
for smooth integrands, and Section~\ref{sec:limit} passes to the limit.

Section~\ref{sec:blocks} deduces Theorem~\ref{main} from these
supports using the quasiconvexity of the Burkholder--\v Sver\'ak
integrand $L$, due to Agazzi et al.~\cite{Ag}. We call this result
the \emph{disk inequality} and include a proof in
Appendix~\ref{app:disk}. On symmetric matrices, Guerra \cite{Gu}
used Morse theory to prove quasiconvexity of the Burkholder function
and of the separating functions introduced by Sz\'ekelyhidi
\cite{Szekelyhidi}.

In Section~\ref{sec:flow}, Proposition~\ref{flow} gives a second
proof of Theorem~\ref{main} using a continuously varying contact.
In Section~\ref{sec:obstruction}, Proposition~\ref{separation}
shows that for nonhomogeneous integrands the supports in
Theorem~\ref{support} can be insufficient even when all degrees
are allowed.

\section{The profile and a mixed rank-one test}\label{sec:local}

Throughout this section $p>1$ and $F:\M\to\R$ is rank-one convex
and satisfies \eqref{assumptions}. A \emph{lower support} of $F$
at a matrix $A_0$ is a function $h\le F$ on $\M$ such that
$h(A_0)=F(A_0)$. We call $A_0$ a \emph{contact matrix}.

We recall two elementary facts. First, every real-valued rank-one
convex function is locally Lipschitz. Separate convexity bounds it
above on boxes by its vertex values and below on smaller boxes by
successive midpoint inequalities. Coordinate secants then give the
Lipschitz bound. In particular, continuity is automatic in the
rank-one convex direction of Theorem~\ref{main}.

Second, polyconvexity implies quasiconvexity by Jensen's inequality
and the identity $\int_{\T}\det(A+D\varphi)=\det A$. For continuous $F$, to deduce
rank-one convexity from quasiconvexity, first extend
\eqref{qc} to periodic Lipschitz maps by mollification. Testing with
$a\psi(n\cdot x)$ for $n\in\mathbb Z^2\setminus\{0\}$ and a periodic
sawtooth $\psi$ with two prescribed slopes of mean zero gives
convexity along $a\otimes n$. Approximation of directions finishes
the argument. The usual zero-boundary inequality follows from
\eqref{qc} by extending a test by zero in a containing square and
rescaling. Conversely one may multiply a periodic test by a cutoff
on a square of side $M$, leaving a boundary layer of width one with
bounded gradients, and then let $M\to\infty$.

\subsection{Signed singular values}
Identify $\R^2$ with $\mathbb C$ and write $Az=a_+z+a_-\bar z$. Set
\[
 s=|a_+|,\qquad t=|a_-|,\qquad u=s+t,\qquad v=s-t .
\]
We call $s$ and $t$ the conformal and anticonformal moduli,
respectively. The signed singular values $u,v$ satisfy
$\|A\|_{\op}=u$, $\det A=uv$ and $|A|^2=u^2+v^2$.
Left and right rotations change the phases of $a_+,a_-$ independently.
Consequently
\begin{equation}\label{profile}
 F(A)=f(u,v)=u^pg(w),\qquad w=v/u,\qquad
 g(w)=F(\diag(1,w))\quad(-1\le w\le1)
\end{equation}
for $u>0$. At a nonzero contact matrix $A_0$, the corresponding
value $w_0=v_0/u_0$ is the \emph{contact ratio}. We extend homogeneous
expressions of positive degree by zero at the origin.

Reflection $A\mapsto AS$, $S=\diag(1,-1)$, interchanges $s,t$ and
reverses $v$. It preserves rank-one directions, acts on the lifted
variables by the linear map $(A,d)\mapsto(AS,-d)$ and corresponds to
reflecting the independent variable in \eqref{qc}. Hence it preserves
all three convexity properties.

The function $x\mapsto F(\diag(1,x))$ is a finite convex extension
of $g$ to $\R$. In particular, all its subgradients on $[-1,1]$
are bounded. We use $\partial g(w)$ at interior points only.

At fixed $d=\det A$, the following function is nondecreasing
\cite[Proposition~3.3]{GK}.
\begin{equation}\label{monotone}
 x\longmapsto x^{p/2}g(d/x),\qquad x=u^2\ge |d|,\quad x>0 .
\end{equation}
To see this,
put $r=\sqrt{|d|}$ and $\sigma=\operatorname{sgn}d$. Along the line
$\diag(r,\sigma r)+hE_{12}$, $F$ is even and convex in $h$.
Since $x+d^2/x=2|d|+h^2$ for $x>0$, the larger root $x$ increases
from $|d|$ to infinity for $h\ge0$. For $d=0$ we have $x=h^2$.
For $|w|<1$, $\xi\in\partial g(w)$ and $|w|<x<1$ we obtain
\[
 g(w)\ge x^{p/2}g(w/x)
 \ge x^{p/2}\big[g(w)+\xi(w/x-w)\big].
\]
The last expression agrees with $g(w)$ at $x=1$ and lies below
it on the left. Its left derivative at $1$ is therefore nonnegative,
which gives
\begin{equation}\label{weakBE}
 pg(w)-2w\xi\ge0 \qquad(\xi\in\partial g(w)).
\end{equation}

\subsection{Homogeneous approximation}\label{sec:approx}
For integrands smooth off zero we use the strict ellipticity condition
\begin{equation}\label{strict}
 D^2F(A)[X,X]>0\qquad (A\ne0,\ \operatorname{rank}X=1).
\end{equation}
To preserve homogeneity we average over a logarithmic interval of
radii proportional to $|A|$.

\begin{lemma}\label{approx}
Let $p>1$ and let $F:\M\to\R$ be rank-one convex and satisfy
\eqref{assumptions}. Then $F$ is a locally uniform limit of
rank-one convex functions $F_j$ satisfying \eqref{assumptions}, smooth
off zero and satisfying \eqref{strict}. If $F\ge0$, one can take $F_j\ge0$.
\end{lemma}
\begin{proof}
By local Lipschitz continuity we can control the error from
differentiating the endpoints of the averaging interval.
Let $\rho$ be a nonnegative smooth radial mollifier of mass one
supported in the unit ball of $\R^4$ and put
\[
 V(A,z)=\int_{\R^4} F(A-e^zY)\rho(Y)\dd Y,\quad l(A)=\log|A| .
\]
Since $V(A,z)=e^{-4z}\int_{\R^4}F(Y)\rho(e^{-z}(A-Y))\dd Y$, the
function $V$ is smooth in $(A,z)$. For fixed $z$ it is isotropic,
since $\rho$ is invariant under $Y\mapsto UYU_1$ for $U,U_1\in\SO$, and
rank-one convex, as an average of translates of $F$.
For $0<\delta<1/2$ and $A\ne0$ take
\[
 G_\delta(A)=\frac{1}{|\log\delta|}
 \int_{l(A)+2\log\delta}^{l(A)+\log\delta} V(A,z)\dd z,
 \qquad G_\delta(0)=0 .
\]
Since $V(rA,z+\log r)=r^p V(A,z)$ for $r>0$, $G_\delta$ satisfies
\eqref{assumptions}, and it is smooth off zero. Let $\mathrm{Lip}_F$ be a
Lipschitz constant of $F$ on the ball of radius $2$. On the unit
sphere and for $z\le\log\delta$ we have
$|V(A,z)-F(A)|\le\mathrm{Lip}_F\, e^z\le\mathrm{Lip}_F\,\delta$, since $\rho$ is
supported in the unit ball. Hence $G_\delta\to F$ uniformly on the
unit sphere as $\delta\to0$.

Differentiate twice in a rank-one direction $X$, using subscripts
for derivatives and holding $z$ fixed in $V_X$. Apart from the
nonnegative integral of $V_{XX}$, the terms in
$|\log\delta|(G_\delta)_{XX}$ are
\[
 \left[\,2l_X V_X+l_{XX}V+l_X^2 V_z\,\right]_
 {z=l(A)+2\log\delta}^{z=l(A)+\log\delta}.
\]
On $|A|=1$ and $z\le\log\delta$ the quantities $|V|$, $|D_A V|$
and $|V_z|$ are bounded uniformly. For the last bound estimate
$|V(A,z+h)-V(A,z)|$ by $\mathrm{Lip}_F$ times
$e^z|e^h-1|\int |Y|\rho(Y)\dd Y$ for small $h$. The boundary terms
are therefore bounded in modulus by $C|X|^2$ on the sphere.
The least eigenvalue of $D^2|A|^p$ there is $p\min\{1,p-1\}>0$.
Adding $C'|A|^p/|\log\delta|$ to $G_\delta$, with $C'$ large and
independent of $\delta$, gives \eqref{strict} on the sphere and
hence off zero. For each resulting function $F_j$, homogeneity
and smoothness on the sphere give
$|DF_j(A)|\le C_j|A|^{p-1}$ for $A\ne0$. Thus $F_j$ is $C^1$ at
zero with derivative zero, so convexity holds also on rank-one lines
through zero. Taking $\delta\downarrow0$ gives locally uniform
convergence by homogeneity. If $F\ge0$, then $V\ge0$ and
$G_\delta\ge0$, and the added radial term is nonnegative.
\end{proof}

We record two consequences for $g_j(w)=F_j(\diag(1,w))$.
Convexity and uniform convergence on $[-2,2]$ bound $g_j'$ uniformly
on $[-1,1]$. Moreover, for every $|w|<1$ and $\xi\in\partial g(w)$
there are $w_j\to w$ with $g_j'(w_j)\to \xi$. Indeed, minimize
$g_j(z)-\xi z+(z-w)^2$ over $[-1,1]$. The limiting objective has the
unique minimizer $w$, so the minimizers $w_j$ tend to $w$. They are
eventually interior and then $g_j'(w_j)=\xi-2(w_j-w)$.

\subsection{Which tangents suffice?}
For the rest of this section suppose $F$ is smooth off zero and
satisfies \eqref{strict}. Put
\[
 \kappa=\frac{p-2}{p},\qquad k=|\kappa|,\qquad q=g',\qquad c=g''.
\]
Strict positivity in the direction $E_{22}$ gives
$c>0$ on $[-1,1]$. The restriction to $\diag(1,w)$ is $|w|^p g(1/w)$
outside this interval. Matching derivatives gives
\begin{equation}\label{endder}
 2q(1)=pg(1),\qquad 2q(-1)=-pg(-1).
\end{equation}
At $\diag(1,w)+hE_{12}$ the two moduli are
$\frac12\sqrt{(1+w)^2+h^2}$ and $\frac12\sqrt{(1-w)^2+h^2}$.
For $-1<w<1$ we therefore obtain
\begin{equation}\label{shear}
 0<D^2 F(\diag(1,w))[E_{12},E_{12}]
       =\frac{pg(w)-2wq(w)}{1-w^2}.
\end{equation}

At a contact ratio $w_0\in(-1,1)$ the affine tangent
$\ell_{w_0}(x)=g(w_0)+(x-w_0)q(w_0)$ gives a lower support
$u^p\ell_{w_0}(w)$ by convexity of $g$. Writing
$\ell_{w_0}(x)=C+q(w_0)x$, we distinguish the case
\begin{equation}\label{test}
 C\ge k|q(w_0)|\qquad\Longleftrightarrow\qquad
 \ell_{w_0}(\kappa)\ge0\ \ \text{and}\ \ \ell_{w_0}(-\kappa)\ge0 .
\end{equation}
For $p=2$ we have $\kappa=0$, and \eqref{test} reads
$\ell_{w_0}(0)=g(w_0)-w_0q(w_0)\ge0$, which holds by \eqref{shear}.
For other exponents the same test determines which supports will
work in both proofs.

For $p\ne2$ define the following quantities, with $w<1$ in the
formulas involving a denominator $1-w$.
\begin{align}
 \Delta(w)&=p\ell_w(\kappa)=pg(w)+(p-2-pw)q(w),\label{defD}\\
 b(w)&=\frac{pg(w)-2wq(w)}{1-w},\qquad
 J(w)=\frac{\Delta(w)}{1-w}=b(w)+(p-2)q(w),\label{defb}\\
 \lambda(w)&=q(w)-b(w)=(p-1)q(w)-J(w).\label{deflambda}
\end{align}
By \eqref{endder}, $\Delta(1)=0$. Differentiating \eqref{defD}
gives $\Delta'=p(\kappa-w)c$. Since $c>0$ and $-1<\kappa<1$,
$\Delta$ increases strictly on $[-1,\kappa]$ and decreases strictly
on $[\kappa,1]$. In particular $\Delta>0$ on $[\kappa,1)$.
If \eqref{test} fails, reflect the integrand and contact matrix
together if necessary so that $\Delta(w_0)<0$. Then $w_0<\kappa$,
and there is a unique zero $w_*$ of $\Delta$ in $(w_0,\kappa)$.
We have $\Delta<0$ throughout $[-1,w_*)$ and
\begin{equation}\label{signs}
 b(-1)=0,\; b>0\ \text{on }(-1,1),\;
 (p-2)q(w_*)=-b(w_*)<0,\;
 \Delta(-1)=p(2-p)g(-1)<0.
\end{equation}
Here the assertions about $b$ follow from \eqref{endder}
and \eqref{shear}.

\subsection{A determinant correction}
Let $p\ne2$ and $-1<w<1$. At $(1,w)$ the function
\[
 N(u,v)=a+b(w)(u+v)+\lambda(w)uv
\]
has the same two first derivatives as $f$, and $a$ can be chosen
to match values. The choice of $\lambda$ makes the derivative of
$F-\lambda\det$ in the anticonformal modulus $t$ vanish there,
since
\begin{equation}\label{vanisht}
 f_u(1,w)-f_v(1,w)+\lambda(w)(1-w)
      =pg(w)-(1+w)q(w)+\lambda(w)(1-w)=0.
\end{equation}
The correction applies to $F$ itself. Along a variation for which
$s''=0$, identity~\eqref{vanisht} eliminates the term involving $t''$.
This allows us to test the Hessian on diagonal increments by adding
suitable off-diagonal entries.

\begin{lemma}\label{hessian}
Under the smoothness and strict ellipticity assumptions above, let
$p\ne2$, $-1<w<1$ and $\Delta(w)<0$. Then the two-variable Hessian of
$f(u,v)-\lambda(w)uv$ at $(1,w)$ is positive definite. The coefficient
$\lambda(w)$ is fixed when taking derivatives.
\end{lemma}
\begin{proof}
Suppress the argument $w$. The Hessian is
\[
 \begin{pmatrix} A_2 & E\\ E&c\end{pmatrix},
 \qquad
 A_2=(p-1)(1-w)b+w^2c,\qquad E=(p-1)q-wc-\lambda=J-wc.
\]
If $E>0$, then $0<E<-wc$ since $J<0$. Hence $E^2<w^2c^2<A_2c$,
where the last inequality uses $b>0$ by \eqref{shear}.
Suppose $E\le0$ and put $y=-E/c\ge0$. Use the rank-one increment
\[
 X=\begin{pmatrix}1&\sqrt y\\ \sqrt y&y\end{pmatrix}.
\]
Along $\diag(1,w)+hX$, for small $h$,
\[
 2s=1+w+h(1+y),\qquad
 2t=\sqrt{(1-w+h(1-y))^2+4h^2y}.
\]
Thus $(u',v')=(1,y)$ at zero. Since $s''=0$, the only additional
term in the second derivative of $F-\lambda\det$ is its derivative
in $t$ times $t''$, which vanishes by \eqref{vanisht}.
The determinant is affine on this rank-one line. Thus \eqref{strict}
yields
\[
 0<D^2 F(\diag(1,w))[X,X]
    = A_2+2Ey+cy^2=A_2-E^2/c .
\]
Since $c>0$, the claim follows.
\end{proof}

\section{Global polyconvexity}\label{sec:poly}

\subsection{The coefficient of the determinant}
We keep the assumptions and notation of Section~\ref{sec:local}
and allow nonsmooth $F$. Write $f_+=\max\{f,0\}$.
An expression $a+h_1u+h_2v+\Lambda uv$ is polyconvex if
$h_1\ge |h_2|$. Indeed, $h_1u+h_2v=(h_1+h_2)s+(h_1-h_2)t$ is
convex in $A$. At a normalized contact $(1,w)$, $|w|<1$, fix a
slope $\xi\in\partial g(w)$ and put $\eta=pg(w)-w\xi$. Consider
\begin{equation}\label{planelower}
 P_{w,\xi,\Lambda}(u,v)
 =g(w)+\eta(u-1)+\xi(v-w)+\Lambda(u-1)(v-w).
\end{equation}
At differentiability points $(\eta,\xi)=Df(1,w)$. The condition
$h_1\ge |h_2|$ reads $\eta-\Lambda w\ge|\xi-\Lambda|$, or
\begin{equation}\label{interval}
 \Lambda\in I(w,\xi)=
 \left[\frac{\xi-\eta}{1-w},\frac{\eta+\xi}{1+w}\right].
\end{equation}
Its length is $2(pg(w)-2w\xi)/(1-w^2)$, so the interval is nonempty
by \eqref{weakBE}.

For differentiable profiles and positive singular values, the
interval in \eqref{interval} occurs in the planar criterion of
\v Silhav\'y as stated by Mielke \cite[Theorem~4.1, (22)]{Mie}.
See also the discussion of the work of Rosakis and \v Silhav\'y
in \cite[p.~293]{Mie} and the local conditions in
\cite[(23)--(24)]{Mie}. For signed singular values, Wiedemann and
Peter \cite[Theorem~1.4 and Corollary~1.5]{WP} reduce polyconvexity
to the existence of a convex representative on the diagonal minors
$(u,v,uv)$, with Corollary~1.5 covering finite-valued functions.
Here the issue is to select a single coefficient for each prescribed
subgradient that gives a global lower bound on both orientations.

\begin{proposition}[A global support inequality]\label{projected}
Let $p>2$ and let $F:\M\to\R$ be rank-one convex and satisfy
\eqref{assumptions}. For every $|w|<1$ and every $\xi\in\partial g(w)$
set
\begin{equation}\label{projectioncoef}
 \Lambda=\operatorname{proj}_{I(w,\xi)}\big((p-1)\xi\big).
\end{equation}
Then
\begin{equation}\label{projectedineq}
 P_{w,\xi,\Lambda}(u,v)\le \max\{f(u,v),0\}\qquad(u\ge |v|).
\end{equation}
Equality holds at $(1,w)$ whenever $g(w)\ge0$. On rescaling the base point to
$(u_0,u_0w)$ with $u_0>0$ the determinant coefficient becomes
$u_0^{p-2}\Lambda$.
\end{proposition}

First suppose that $F$ is smooth off zero and satisfies \eqref{strict}.
Write $\xi=q(w)$ and denote the endpoints in \eqref{interval} by
$\lambda_-$ and $\lambda_+$. Direct substitution gives
\begin{equation}\label{projtest}
 (p-1)\xi-\lambda_-=\frac{p\ell_w(\kappa)}{1-w},\qquad
 \lambda_+-(p-1)\xi=\frac{p\ell_w(-\kappa)}{1+w}.
\end{equation}
Thus the projection leaves $(p-1)\xi$ unchanged precisely in
case \eqref{test}. Otherwise we may reflect so that $\Delta(w)<0$.
Then $\Lambda=\lambda_-=\lambda(w)$ from \eqref{deflambda}.
Reflection sends $(w,\xi,\Lambda)$ to $(-w,-\xi,-\Lambda)$.

\subsection{When the coefficient is unchanged}
Suppose \eqref{test} holds at $w_0$. After reflection write
$\ell_{w_0}(x)=C-\mu x$, with $\mu\ge0$ and $C\ge\kappa\mu$. Then
$f\ge T=u^{p-1}(Cu-\mu v)$. Here $\xi=-\mu$,
$\eta=pC-(p-1)\mu w_0$ and $\Lambda=(p-1)\xi$. After the terms
containing $w_0$ cancel, formula \eqref{planelower} becomes
\[
 N_T=-(p-1)C+pCu+\mu\big((p-2)-(p-1)u\big)v .
\]
We show $N_T\le T_+$, which implies \eqref{projectedineq} since
$T\le f$. If $Cu\ge \mu v$, this follows from
\begin{equation}\label{polyid}
 T-N_T=C(p-1)(u-1)^2+
 [u^{p-1}-1-(p-1)(u-1)](Cu-\mu v)\ge0 ,
\end{equation}
where the bracket is nonnegative by convexity of $u^{p-1}$.
If $Cu<\mu v$, then $\mu>0$. Put $\tau=(p-2)/(p-1)$. For $u\ge\tau$
the slope of $N_T$ in $v$ is nonpositive, whence
\[
 N_T(u,v)\le N_T(u,Cu/\mu)=-C(p-1)(u-1)^2 .
\]
For $u<\tau$ the slope is positive. Use $v\le u$ and
$\mu\le C/\kappa$ to get
\[
 N_T(u,v)\le N_T(u,u)\le C\big[2pu-p+1-p(p-1)u^2/(p-2)\big]\le -C/(p-1),
\]
since the quadratic in the bracket is maximal at $u=\tau$.
This proves \eqref{projectedineq} in the first case. The separate
estimate for $Cu<\mu v$ is needed because the last term in
\eqref{polyid} can be negative.

\subsection{When the projection moves the coefficient}
We use the coordinates
\[
 X=u+v=2s,\qquad Y=uv=\det A .
\]
Up to reflection and normalization these are the variables used
by Guerra and Kristensen \cite[Proposition~4.8]{GK} for the positive
part of the Burkholder integrand, following Iwaniec and
Lutoborski \cite{IL}. Convexity in these variables can fail even
for $F=u^p$. Indeed, writing $r=\sqrt{X^2/4-Y}$ and $u=X/2+r$ gives
\[
 \partial_{YY}(u^p)=
 \frac{p u^{p-2}}{4r^3}\big((p-2)r-X/2\big)<0
 \qquad\left(X>0,\quad 0<r<\frac{X}{2(p-2)}\right).
\]
We therefore keep the original profile only on the interval where
Lemma~\ref{hessian} applies.

\begin{lemma}\label{convexextension}
Let $p>2$ and let $F$ satisfy the assumptions of
Proposition~\ref{projected}. Suppose in addition that $F$ is smooth
off zero and satisfies \eqref{strict}. Fix $w_0\in(-1,1)$ with
$\Delta(w_0)<0$, and let $w_*$ be the unique zero of $\Delta$ in
$(w_0,\kappa)$. Then there is a convex function $W$ on $[0,\infty)\times\R$,
nondecreasing in its first argument, such that
\[
 W(u+v,uv)\le f(u,v)_+\qquad (u\ge |v|),
\]
with equality to $f(u,v)$ for $u>0$ and $-1\le v/u\le w_*$.
\end{lemma}
\begin{proof}
Set $m=-q(w_*)=b(w_*)/(p-2)>0$. The tangent at $w_*$ is
$m(\kappa-w)$, so $g(w)\ge m(\kappa-w)>0$ for $w\le w_*$. Put
\begin{equation}\label{clipped}
 \widehat g(w)=
 \begin{cases}
  g(w) & w\le w_*,\\
  m(\kappa-w)_+ & w>w_* .
 \end{cases}
\end{equation}
The two branches of \eqref{clipped} have matching first derivatives
at $w_*$. Thus $\widehat g$ is convex, and $\widehat g\le g_+$
by the tangent inequality.
Write $a_\kappa=\kappa/(1+\kappa)^2<1/4$. For $X>0$ and
$Y<a_\kappa X^2$ set
\begin{equation}\label{inverseXY}
 u=\tfrac12\big(X+\sqrt{X^2-4Y}\big),\quad v=X-u,\quad
 W(X,Y)=u^p\widehat g(v/u).
\end{equation}
For $X>0$ and $Y\ge a_\kappa X^2$ set $W=0$. This gives
$W(u+v,uv)=u^p\widehat g(v/u)$ on the cone minus the ray $v=-u$,
since $Y/X^2=w/(1+w)^2$ increases strictly
with $w$ on $(-1,1)$. The continuous extension to $X=0$ is
$W(0,Y)=g(-1)(-Y)_+^{p/2}$, as follows from \eqref{inverseXY}.
Since $g(-1)>0$ by \eqref{signs}, this gives the value
$f(u,-u)=f(u,-u)_+$ on the remaining ray.

On the region $-1<w<w_*$ we have
\[
 W_X=u^{p-1}b(w)>0,\qquad W_Y=u^{p-2}\lambda(w).
\]
Indeed, $f_u=W_X+vW_Y$ and $f_v=W_X+uW_Y$ there, so these formulas
follow from \eqref{vanisht}, $f_v(1,w)=q(w)=b(w)+\lambda(w)$ and
homogeneity.
The map $\Theta(u,v)=(u+v,uv)$ has Jacobian determinant $u-v>0$.
The chain rule gives
\begin{equation}\label{congruence}
 \begin{aligned}
 (D\Theta)^{T}D^2W\,D\Theta
 &=D^2 f(u,v)-W_Y D^2(uv)\\
 &=u^{p-2}\begin{pmatrix}
 (p-1)(1-w)b+w^2c & J-wc\\ J-wc & c
 \end{pmatrix}.
 \end{aligned}
\end{equation}
The $2\times2$ matrix on the right of \eqref{congruence} is the
Hessian of $f-\lambda(w)uv$ at $(1,w)$, with $w$ held fixed in the
coefficient. It is positive definite by Lemma~\ref{hessian}.
Since $D\Theta$ is invertible, $D^2W$ is positive definite there.
For $w_*<w<\kappa$, the same calculation with the affine profile
$m(\kappa-w)$ gives $b=m(p-2)>0$ and $J=c=0$. Thus $W_X>0$ and
$D^2W$ is positive semidefinite in this region.

Across $w=w_*$ the first derivatives agree. Each line intersects
the interface $Y=w_*X^2/(1+w_*)^2$ at most twice unless it lies on
it. At each crossing the one-dimensional derivatives agree, so the
restriction to the line remains convex. A line contained in the
interface is possible only for $w_*=0$. On that line
$W(X,0)=g(0)X^p$ is convex since $g(0)>0$ in this case.

Near $w=\kappa$ the affine profile
continues smoothly past $\kappa$ with the same Hessian calculation.
Here $W$ is the maximum of this locally convex continuation and zero.
Thus $W$ is locally convex on the open half-plane $X>0$ and hence
convex there by restriction to segments. It is also nondecreasing
in $X$ on every horizontal line. Both properties extend to $X=0$
by continuity.
\end{proof}

The function $(A,d)\mapsto W(2s(A),d)$ is convex because
$s$ is convex and $W$ is convex and nondecreasing in its first
argument. Its restriction to $d=\det A$ is a single polyconvex
minorant of $F_+$ agreeing with $F$ throughout $-1\le v/u\le w_*$.
Under the hypotheses of Lemma~\ref{convexextension},
Remark~\ref{rem:alternative} proves the global bound
\eqref{projectedineq} directly for a fixed contact ratio $w_0$.

\begin{proof}[Completion of the proof of Proposition~\ref{projected}]
In the remaining smooth case take $\Delta(w_0)<0$ after reflection,
so that $w_0<w_*$. By the proof of Lemma~\ref{convexextension},
$W$ is differentiable at the image
$(1+w_0,w_0)$ of $(1,w_0)$, with value $g(w_0)$ and gradient
$(b(w_0),\lambda(w_0))$. By convexity, the supporting plane of $W$
there lies below $W$ on $[0,\infty)\times\R$. Substituting
$(X,Y)=(u+v,uv)$ in this plane gives
\[
 g(w_0)+b(w_0)(u+v-1-w_0)+\lambda(w_0)(uv-w_0).
\]
Since $\xi-\lambda(w_0)=b(w_0)=\eta-\lambda(w_0)w_0$, this is exactly
\eqref{planelower} with $\Lambda=\lambda(w_0)=\lambda_-$, the projected
coefficient by \eqref{projtest}. Lemma~\ref{convexextension} now gives
$P_{w_0,\xi,\Lambda}(u,v)\le W(u+v,uv)\le f(u,v)_+$.

For a general $F$ and a prescribed $\xi\in\partial g(w)$ take the
approximants and the points $w_j$ of Section~\ref{sec:approx} with
$g_j'(w_j)\to\xi$. Both endpoints in \eqref{interval} converge,
since $|w|<1$. The projection onto a closed interval is continuous
in its argument and in both endpoints, including for a singleton.
Pass to the limit in \eqref{projectedineq}. Equality at the stated
contacts follows by evaluation, and rescaling
$P$ to $u_0^pP(u/u_0,v/u_0)$ gives the claimed coefficient.
\end{proof}

\subsection{The classification}
\begin{proof}[Proof of Theorem~\ref{poly}]
Suppose $p>2$ and $F\ge0$. Proposition~\ref{projected} gives a
polyconvex lower support at every point with $|v|<u$. At
$v=\sigma u$, $\sigma=\pm1$, a lower support is
\[
 g(\sigma)(\sigma\det A)_+^{p/2}.
\]
It is convex in the determinant and lies below $F$ by
\eqref{monotone} and nonnegativity. The zero function supports $F$
at the origin.

For $p=2$, \eqref{weakBE} gives $g(w)-w\xi\ge0$ for every
$\xi\in\partial g(w)$, without a sign assumption on $F$. The tangent
inequalities for the profile give
\begin{equation}\label{quadraticrep}
 F(A)=\sup_{\substack{|w|<1\\ \xi\in\partial g(w)}}
 \big\{(g(w)-w\xi)\|A\|_{\op}^2+\xi\det A\big\}.
\end{equation}
Indeed, for $u>0$ this is the perspective formula
$F=xg(d/x)$ with $x=u^2$ and $d=\det A$. At $|v|=u>0$ equality
follows by boundedness of the slopes as $w$ approaches the endpoint.
At zero both sides vanish.

In both cases take the supremum of the corresponding convex
functions of $(A,d)$, with $d$ replacing $\det A$. This yields a
convex representative, finite everywhere. Indeed, given $(A,d)$,
choose $H$ with $\det H=d-\det A$. Then
\[
 \tfrac12\big(\det(A+H)+\det(A-H)\big)=\det A+\det H=d .
\]
Thus $(A,d)$ is the midpoint of two points on the determinant graph,
where the supremum is finite.

Finally any finite convex representative is the supremum of its
affine minorants. Thus a polyconvex $F$ is a supremum of expressions
$a+\langle M,A\rangle+\lambda\det A$, where $M\in\M$ and
$\langle M,A\rangle=\operatorname{tr}(M^TA)$. For $p>2$ evaluate a
single such lower bound at $\rho A$, divide by $\rho^p$ and let
$\rho\to\infty$ to obtain $F(A)\ge0$. For $1<p<2$, division by
$\rho^2$ and passage to the limit give $\lambda\det A\le0$ for all
$A$, forcing $\lambda=0$ in every support. This proves convexity.
The converse in (iii) is immediate.
\end{proof}

\section{Two forms of lower support}\label{sec:blocks}

\subsection{The disk inequality and homogeneous supports}
We use the function of Burkholder and \v Sver\'ak \cite{Bu,Sv90},
its rescalings and their differences from the determinant. For $r>0$ set
\begin{equation}\label{blocks}
 L(A)=
 \begin{cases}
  \det A & u\le1,\\
  2s-1 & u\ge1,
 \end{cases}
 \quad L_r(A)=r^2L(A/r),\quad
 D_r=L_r-\det=(u-r)_+(r-v).
\end{equation}
The two formulas for $L$ agree at $u=1$. The disk inequality of
Agazzi et al.~\cite[Theorem~1]{Ag} is \eqref{qc} for $L$ at every
matrix (Theorem~\ref{disk} in Appendix~\ref{app:disk}). By rescaling and the
null Lagrangian property of the determinant, $L_r$ and $D_r$ are
quasiconvex. Nonnegative superpositions retain this property whenever
the integrals converge absolutely and uniformly on bounded matrix
sets, by Fubini's theorem. The weights must be nonnegative, whereas
$D_r$ itself is negative when $u\ge v>r$.

Recall that $k=|p-2|/p$. For $p\ne2$ the two functions $u^p(k\pm w)$
are quasiconvex. In our normalization, the two integral formulas of
Baernstein and Montgomery-Smith \cite[(1.2b) and (1.2a)]{BM} read
\begin{align}
 u^p(k-w)&=(p-1)(p-2)\int_0^\infty D_r\,r^{p-3}\dd r
                      && (p>2),\label{rayhigh}\\
 u^p(k+w)&=(p-1)(2-p)\int_0^\infty L_r\,r^{p-3}\dd r
                      && (1<p<2).\label{raylow}
\end{align}
Both identities follow by splitting the integral at $u$.
In \eqref{rayhigh}, $D_r$ is bounded near zero uniformly on bounded
matrix sets and vanishes above $u$. In fact,
\[
 \int_0^u(u-r)(r-v)\,r^{p-3}\dd r
 =u^p\Big(\frac{1+w}{p-1}-\frac{w}{p-2}-\frac1p\Big).
\]
In \eqref{raylow} one has $L_r=2rs-r^2$ for $r\le u$ and
$L_r=\det A$ for $r\ge u$, so that
\[
 \int_0^\infty L_r\,r^{p-3}\dd r
 =u^p\Big(\frac{1+w}{p-1}-\frac1p+\frac{w}{2-p}\Big).
\]
Here $L_r=O(r)$ at zero and $L_r=O(1)$ at
infinity uniformly for bounded $A$. Reflection gives the other sign.

\begin{lemma}\label{raycriterion}
For $C,\zeta\in\R$ the function $T=u^p(C+\zeta w)$ is rank-one convex if and
only if $C\ge k|\zeta|$. Under this condition it is quasiconvex.
\end{lemma}
\begin{proof}
On the line $\diag(1,x)$ the function equals $C+\zeta x$ for $|x|\le1$
and $|x|^p(C+\zeta/x)$ otherwise. The derivative jumps at $1$ and $-1$
are $pC+(p-2)\zeta$ and $pC-(p-2)\zeta$, respectively. Both must be
nonnegative. Conversely, for $p\ne2$, the condition puts $T$ in
the positive cone generated by $u^p(k\pm w)$. For $p=2$ use
$T=Cu^2+\zeta\det A$ and convexity of $u^2$.
\end{proof}

\begin{remark}[Comparison at the origin]\label{rem:origin}
Quasiconvexity at zero already follows from
\cite[Theorem~4.2]{GK} and \cite[Corollary~2]{Ag}. In the
normalization of \cite{GK}, put $B_p(A)=u^p(k+w)$. The integrand in
\cite[(2)]{Ag} equals $\frac{p}{2(p-1)}B_p(A)$ for $1<p<2$ and
$\frac p2 B_p(A\diag(1,-1))$ for $p\ge2$. Both normalizations
therefore give the same quasiconvexity assertion.

By \eqref{weakBE}, $g(0)\ge0$. For $p>2$, if $F$ takes a negative
value, \eqref{monotone} gives a negative endpoint value of $g$.
Reflect so that $g(-1)<0$ and multiply $F$ by a positive constant
to match $B_p$ at $\diag(1,-1)$. For $1<p<2$, if $F\not\equiv0$,
at least one endpoint value is positive. Indeed, if both were
nonpositive, convexity and $g(0)\ge0$ would force equality in
the midpoint inequality and hence $g\equiv0$. Reflect and rescale
to match $B_p$ at $\diag(1,1)$.

In both cases \eqref{profile} gives the required dependence on
$(u^2,\det A)$. By \cite[Theorem~4.2]{GK} the normalized integrand
dominates $B_p$ and agrees with it at zero. The other cases are
immediate or follow from Theorem~\ref{poly}(ii).
\end{remark}

\begin{remark}[Subquadratic growth]
For $1<p<2$ the positive part of $u^p(k+w)$ is quasiconvex by
\eqref{raylow} and stability under finite maxima in
\eqref{qc}: if two functions satisfy \eqref{qc}, so does their
maximum. On diagonal matrices in the open region
$|v|<u$, $k+v/u>0$, its Hessian has zero $vv$ entry and mixed
entry $(p-1)u^{p-2}\ne0$. It is therefore not convex. This is the
Burkholder example of \cite[Remark~1.4]{GK}, up to normalization.
\end{remark}

\subsection{The support theorem}
The first support below lifts an affine minorant of the profile.
The second is affine in $u+v$ and $uv$ up to a radius $R$, with
additional terms involving $D_r$ above that radius. The construction
of both supports is independent of the disk inequality. We use
that inequality to prove their quasiconvexity.

\begin{theorem}\label{support}
Let $p>1$ and let $F:\M\to\R$ be continuous, rank-one convex and
satisfy \eqref{assumptions}. At every matrix $A_0$ there is a lower
support of one of the following forms, allowing reflection in the
second form.
\begin{align}
 h&=u^p(C+\zeta w),\qquad C\ge k|\zeta|,\quad C,\zeta\in\R,\label{typeI}\\
 h&=a+b(u+v)+\lambda uv+
       \alpha D_R+\beta\int_R^\infty D_r\,r^{p-3}\dd r ,
       \quad b,\alpha,\beta\ge0,\quad a,\lambda\in\R .
       \label{typeII}
\end{align}
In \eqref{typeII} one can take $R\ge\|A_0\|_{\op}$, $R>0$.
The support at zero can always be chosen as in \eqref{typeI}.
\end{theorem}

The last two terms of \eqref{typeII} are the integral of $D_r$
against the nonnegative measure on radii
\[
 \alpha\delta_R+\beta\,\mathbf{1}_{[R,\infty)}(r)\,r^{p-3}\dd r .
\]

\begin{proof}[Deduction of Theorem~\ref{main}]
The first form is quasiconvex by Lemma~\ref{raycriterion}. In the
second form $u+v=2s$ is convex, $uv$ is a null Lagrangian, and the
integral is over a bounded range of radii on bounded matrix sets.
Thus the second form is also quasiconvex. For a support at $A_0$,
\[
 F(A_0)=h(A_0)\le\int_{\T} h(A_0+D\varphi)\dd x
                   \le\int_{\T} F(A_0+D\varphi)\dd x .
\]
The converse was recalled in Section~\ref{sec:local}.
\end{proof}

For the proof of Theorem~\ref{support}, we normalize nonzero contacts
to $u_0=1$. Indeed $h_\rho(A)=\rho^p h(A/\rho)$ preserves the two forms
and sends the cutoff $R$ to $\rho R$, since
$\rho^2D_r(A/\rho)=D_{\rho r}(A)$. For smooth strictly elliptic
integrands and $|w_0|<1$, any tangent satisfying~\eqref{test}
gives a support of type~\eqref{typeI}. Section~\ref{sec:cutoff}
treats the remaining interior contacts. We then pass to the limit
in Section~\ref{sec:limit} to obtain the general result.

\section{Joining two lower bounds at one radius}\label{sec:cutoff}

Under the assumptions of Theorem~\ref{support}, suppose $F$ is smooth
off zero and satisfies \eqref{strict}. Fix $u_0=1$, $|w_0|<1$ and
suppose \eqref{test} fails. Then $p\ne2$, and after reflection if
necessary we have $\Delta(w_0)<0$. We need a comparison with $F$
itself, including the region where $F$ is negative. Write
\[
 b_0=b(w_0),\quad \lambda_0=\lambda(w_0),\quad
 N=a_0+b_0(u+v)+\lambda_0uv,\quad
 a_0=g(w_0)-b_0(1+w_0)-\lambda_0w_0 .
\]
Thus $N$ touches $f$ to first order at $(1,w_0)$. At the unique
zero $w_*$ of $\Delta$ in $(w_0,\kappa)$, the tangent to $g$
passes through $(\kappa,0)$. Put
\begin{equation}\label{defB}
 m=-q(w_*),\qquad B(u,v)=m u^p(\kappa-v/u),\qquad
 H(u)=N_v-B_v=b_0+\lambda_0u+m u^{p-1}.
\end{equation}
In particular $B\le f$ everywhere. Since $m(p-2)>0$,
$H$ is strictly convex for $u>0$, with
\[
 H(0)=b_0>0,\qquad H(1)=q(w_0)-q(w_*)<0.
\]
Also $H(u)\to+\infty$ at infinity. For $p>2$ this follows from $m>0$.
For $1<p<2$ we have $q(w_0)>0$ by \eqref{defb} and $J(w_0)<0$,
so $\lambda_0=(p-1)q(w_0)-J(w_0)>0$.
Let $r_1<1<R$ be the two positive roots of $H$. Both roots give
agreement of the slopes in $v$. The larger root is beyond the
contact radius $1$ and has $H'(R)>0$, the sign needed for the
coefficient of $D_R$ in Corollary~\ref{glue}.

Continue $g$ to the right of $w_*$ by its tangent there, keeping
the negative values of the tangent. More precisely, set
\[
 \bar g(w)=
 \begin{cases}
   g(w) & w\le w_*,\\
   m(\kappa-w) & w>w_*,
 \end{cases}
 \qquad
 \bar f(u,v)=u^p\bar g(v/u).
\]
Then $\bar g$ is convex and $C^1$, and $B\le\bar f\le f$.

\begin{proposition}[Comparison up to the second root]\label{comparison}
Under the assumptions of Theorem~\ref{support}, suppose $p\ne2$,
$F$ is smooth off zero and satisfies \eqref{strict}, and
$|w_0|<1$ with $\Delta(w_0)<0$. With $N,\bar f$ as above and $R$
the larger zero of $H$ in \eqref{defB}, one has
\[
 N(u,v)\le\bar f(u,v)\le f(u,v)\qquad (|v|\le u\le R).
\]
Moreover $B(R,v)-N(R,v)$ is a strictly positive constant independent of $v$.
\end{proposition}
\begin{proof}
Put
\[
 \Phi(u,w)=\bar f(u,uw)-N(u,uw),\qquad
 K(u)=\min_{-1\le w\le1}\Phi(u,w).
\]
The function $K$ is continuous up to $u=0$. We prove that it is
positive on $[0,R]$ except at $u=1$, where it vanishes.

For $0<u<r_1$ the slope $N_v$ exceeds the largest slope of $\bar f$
in $v$ by $H(u)>0$. The minimum is attained at $v=u$. Using
$\bar g(1)=m(\kappa-1)$ and $p(\kappa-1)=-2$, we get
$K(u)=-\frac{2m}{p}u^p-a_0-2b_0u-\lambda_0u^2$ and $K'(u)=-2H(u)<0$.

For $r_1<u<R$ the slope inequality reverses. There is a unique
minimizer $v(u)\in[-u,uw_*)$. Indeed, $\bar f-N$ is convex in $v$,
strictly convex for $v\le uw_*$ since $c>0$, and strictly increasing
for $v\ge uw_*$, where its slope in $v$ is $-H(u)>0$.
The minimizing ratio $w(u)=v(u)/u$ is continuous by compactness
and uniqueness. For two nearby radii, evaluating $\Phi$ at their
respective minimizing ratios bounds the difference quotient of $K$
between two partial difference quotients with the ratio held fixed.
They have the same limit. Thus
\[
 K'(u)=\partial_u\Phi(u,w(u))
      =(\bar f-N)_u(u,v(u))+w(u)(\bar f-N)_v(u,v(u)).
\]

At a minimizer $v(u)=-u$ the one-sided slope inequality reads
$u^{p-1}q(-1)\ge b_0+\lambda_0u$. Hence, including at a transition
to the endpoint, \eqref{endder} gives
\[
 K'(u)=p g(-1)u^{p-1}+2\lambda_0u
       =-2\big(u^{p-1}q(-1)-\lambda_0u\big)\le-2b_0<0.
\]
At a stationary point of $K$ in $(r_1,R)$ the minimizer is therefore
interior, with $-1<w=w(u)<w_*$. Here $\bar f=f$ locally.
First $(f-N)_v=0$ by minimality in $v$, and then $(f-N)_u=0$
by the formula for $K'$. Hence
\[
 f_v=b_0+\lambda_0u,\qquad f_u=b_0+\lambda_0v,\qquad
 \lambda_0=u^{p-2}\lambda(w).
\]
The third identity follows by subtraction and \eqref{vanisht}.
As $w<w_*$, Lemma~\ref{hessian} and homogeneity give positive
definiteness of the Hessian of $f-N$ at this point. It is a strict
local minimum in the two variables. By continuity of the minimizer
and $w<w_*$, it gives a strict local minimum of $K$ as well.

At $u=1$ the minimizing ratio is $w_0$ and $K(1)=K'(1)=0$,
since $N(1,\cdot)$ is the tangent $\ell_{w_0}$ to $\bar g$ at
$w_0$ and $N$ touches $f$ to first order at $(1,w_0)$.
Thus $1$ is a strict local minimum of $K$. If $K(u_2)\le0$ for
some $u_2\in[r_1,R]\setminus\{1\}$, the maximum of $K$ on the
closed interval between $1$ and $u_2$ is positive and attained in
its interior. Such a maximum would be stationary and hence a strict
local minimum, a contradiction. This proves strict positivity also
at the two roots, without differentiating there. The decrease on
$(0,r_1)$ and continuity give positivity on $[0,r_1]$.

Finally $H(R)=0$ makes $B(R,v)-N(R,v)$ independent of $v$.
Since $\bar f\ge B$ with equality for $w\ge w_*$, this constant
equals $K(R)>0$.
\end{proof}

\begin{corollary}\label{glue}
Under the hypotheses and with the notation of
Proposition~\ref{comparison}, a lower support of the form
\eqref{typeII} at $(1,w_0)$ is
\begin{equation}\label{glued}
 h=N+H'(R)D_R+
       m(p-1)(p-2)\int_R^\infty D_r\,r^{p-3}\dd r .
\end{equation}
\end{corollary}
\begin{proof}
Take $h=N$ up to $R$ and $h=B-K(R)$ above $R$. By
Proposition~\ref{comparison} the two pieces agree at $R$ and yield
a lower support. To recover \eqref{glued}, write $h=P(u)+vQ(u)$.
The jump of $Q'$ at $R$ is $-H'(R)$ and that of $P'$ is $RH'(R)$,
using $H(R)=0$. On $u>R$,
\[
 -Q''=m(p-1)(p-2)u^{p-3},\qquad P''=-uQ'' .
\]
Integrating twice and using $D_r=(u-r)_+(r-v)$ gives \eqref{glued}.
The coefficients of $D_R$ and of the integral are both positive
because $H'(R)>0$ and $m(p-2)>0$.
\end{proof}

\begin{example}\label{worked}
Even for $F(A)=|A|^4$, the homogeneous tangent need not work.
Here $g(w)=(1+w^2)^2$. At $w_0=-1/2$ the tangent is
$\ell_{w_0}(x)=5/16-5x/2$ and $\ell_{w_0}(1/2)=-15/16$.
Instead $w_*=-1/3$, $m=40/27$ and
\[
 N=-\tfrac{35}{16}+\tfrac52(u+v)-5uv,\qquad
 H(u)=\tfrac52-5u+\tfrac{40}{27}u^3 .
\]
The two positive roots are $r_1=3(\sqrt3-1)/4$ and $R=3/2$.
At the larger root, $H'(R)=5$ and
$K(R)=B(R,0)-N(R,0)=35/16$. Thus $h=B-35/16$ for $u\ge3/2$.
Formula \eqref{glued} gives $h=N+5D_{3/2}+
\frac{80}{9}\int_{3/2}^\infty D_r\,r\dd r$. This example isolates
the obstruction to using homogeneous tangents even when the original
integrand is convex. Figure~\ref{fig:example} illustrates the
construction.
\end{example}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>=stealth,xscale=.955]
 \begin{scope}[x=4.05cm,y=0.93cm]
 \draw[->,black!65] (-.88,0)--(.8,0) node[right] {$w$};
 \draw[->,black!65] (0,-1.07)--(0,3.48);
 \draw[blueink,very thick,domain=-.875:.76,samples=60] plot (\x,{(1+\x*\x)^2});
 \draw[rust,thick,dashed,domain=-.86:.55] plot (\x,{.3125-2.5*\x});
 \draw[curvegreen,thick,domain=-.86:.7] plot (\x,{40/27*(.5-\x)});
 \draw[black!55,densely dotted] (-.5,0)--(-.5,1.5625) (-.3333,0)--(-.3333,1.23457)
 (.5,0)--(.5,-.9375);
 \fill[blueink](-.5,1.5625)circle(1.7pt) (-.33333,1.23457)circle(1.7pt);
 \fill[rust](.5,-.9375)circle(1.7pt);
 \fill[curvegreen](.5,0)circle(1.7pt);
 \node[below] at (-.53,0) {$w_0$};
 \node[below] at (-.305,0) {$w_*$};
 \node[above] at (.51,.045) {$\kappa$};
 \node[blueink] at (.71,2.77) {$g$};
 \node[curvegreen,anchor=south] at (.32,.39) {$\ell_{w_*}$};
 \node[rust,anchor=east] at (.31,-.78) {$\ell_{w_0}$};
 \end{scope}
 \begin{scope}[xshift=4.7cm,x=3.45cm,y=1.09cm]
 \draw[->,black!65](-.04,0)--(2.01,0) node[right] {$u$};
 \draw[->,black!65](0,-1.03)--(0,3.02);
 \draw[blueink,very thick,domain=0:1.858,samples=60] plot (\x,{2.5-5*\x+40*\x*\x*\x/27});
 \draw[black!55,densely dotted] (1,0)--(1,-1.01852);
 \fill[blueink](.54904,0)circle(1.7pt) (1.5,0)circle(1.7pt) (1,-1.01852)circle(1.7pt);
 \node[below left] at (.55,0) {$r_1$};
 \node[below right] at (1.5,0) {$R$};
 \node[above] at (1,0) {$1$};
 \node[blueink] at (1.64,2.33) {$H$};
 \end{scope}
\end{tikzpicture}
\caption{The construction in Example~\ref{worked}. Left, the tangent
at $w_0$ is negative at $\kappa$, while the tangent at $w_*$ vanishes
there. Right, the second zero of the slope difference $H$ determines
where the two pieces of the support meet.}\label{fig:example}
\end{figure}

\begin{remark}[An alternative proof of the projected bound]\label{rem:alternative}
For $p>2$, Proposition~\ref{comparison} also gives a direct proof
of \eqref{projectedineq} when $F$ satisfies \eqref{strict}, is smooth off
zero and $\Delta(w_0)<0$.
Lemma~\ref{convexextension} gives the additional conclusion that a
single convex extension works throughout an interval of ratios.

Indeed, by \eqref{projtest} the projected plane is $N$.
Proposition~\ref{comparison} gives $N\le f$ for $u\le R$.
Since $J(w_0)=b_0+(p-2)q(w_0)<0$ and $b_0>0$, we have
$q(w_0)<0$ and $\lambda_0=q(w_0)-b_0<0$. On the ray where $B$
vanishes, set
\[
 n(u)=N(u,\kappa u)=a_0+(1+\kappa)b_0u+\kappa\lambda_0u^2 .
\]
This quadratic is strictly concave, and
\[
 n(1)=\ell_{w_0}(\kappa)=\frac{\Delta(w_0)}p<0,\qquad
 n'(1)=(1-\kappa)b_0+2\kappa q(w_0)=\frac{2J(w_0)}p<0 .
\]
Consequently $n(u)<0$ for $u\ge1$. Fix $u\ge R$. If $v\ge\kappa u$,
then $N_v=b_0+\lambda_0u\le q(w_0)<0$ gives $N(u,v)\le n(u)<0$.
If $v\le\kappa u$, then $(N-B)_v=H(u)\ge0$ gives
$N(u,v)-B(u,v)\le n(u)<0$. Since $B\le f$, both cases give
$N\le f_+$, as required.
\end{remark}

\subsection{Exact supports without smoothness}\label{sec:limit}
\begin{proof}[Proof of Theorem~\ref{support}]
Let $F_j$ be the approximations of Lemma~\ref{approx} with profiles
$g_j$. Recall from Section~\ref{sec:approx} that $g_j$ and
$g_j'$ are uniformly bounded on $[-1,1]$.

Consider first a nonzero contact, normalized to $u_0=1$, and take
$w_j\in(-1,1)$ tending to $w_0\in[-1,1]$. At $(1,w_j)$ take the
homogeneous tangent from \eqref{test} or the support \eqref{glued}
of Corollary~\ref{glue}.
Pass to a subsequence of a fixed type and orientation, reflecting
both the profiles and the ratios if necessary. For \eqref{typeI}
both coefficients are bounded by the profile and derivative bounds,
so a further subsequence gives convergence of both coefficients.
For \eqref{glued}, the inequality $J_j(w_j)<0$ gives
\[
 0<b_j(w_j)<|p-2|\,|g_j'(w_j)|.
\]
Thus $a_{0,j},b_{0,j},\lambda_{0,j}$ and $m_j$ are bounded as well.
After a further subsequence they converge, and $R_j\to R$ in the
extended interval $[1,\infty]$. If $R<\infty$, the two coefficients
\[
 \alpha_j=\lambda_{0,j}+(p-1)m_jR_j^{p-2},\qquad
 \beta_j=m_j(p-1)(p-2)
\]
converge. The corresponding terms in \eqref{glued} converge locally
uniformly because $R_j\ge1$, $D_r$ is jointly continuous in $A,r$
and $D_r(A)=0$ for $r\ge u$. If $R=\infty$, both terms eventually
vanish on each compact set, irrespective of the size of $\alpha_j$.
In that case take $\alpha=\beta=0$ and any finite $R\ge1$ in
\eqref{typeII}.

In either construction, undo any reflection. Local uniform
convergence of the supports and of $F_j$ preserves the lower bound
and contact at $(1,w_0)$, including $w_0=\pm1$.
Scaling gives all nonzero contacts.

At zero we can work directly with the original profile. Recall
that $\kappa=(p-2)/p$ and $k=|\kappa|$. The convex extension
$x\mapsto F(\diag(1,x))$ equals $|x|^pg(1/x)$ for $|x|>1$.
Comparing its one-sided derivatives at $1$ and $-1$ gives
\[
 2g'_-(1)\le pg(1),\qquad 2g'_+(-1)\ge-pg(-1).
\]
The two endpoint supporting lines therefore yield
\[
 g(\kappa)\ge g(1)-\tfrac2p g'_-(1)\ge0,\qquad
 g(-\kappa)\ge g(-1)+\tfrac2p g'_+(-1)\ge0 .
\]
For $k>0$, let $w$ minimize $g$ on $[-k,k]$. If $-k<w<k$,
take $\xi=0\in\partial g(w)$, so $g(w)\ge0$ by \eqref{weakBE}.
If $w=-k$ take $\xi=g'_+(-k)\ge0$, and if $w=k$ take
$\xi=g'_-(k)\le0$. In each case $g(w)+\xi(x-w)$ is a supporting
line of $g$ nonnegative on $[-k,k]$. For $k=0$ use the line
$g(0)+\xi x$ with any $\xi\in\partial g(0)$ and apply \eqref{weakBE}.
Writing the resulting line as $C+\xi x$, its nonnegativity at
$\pm k$ gives $C\ge k|\xi|$. Thus its homogeneous lift is a lower
bound of type~\eqref{typeI} with equality at the origin.
\end{proof}

\section{A support with a continuously varying contact}\label{sec:flow}

For smooth strictly elliptic integrands, a single lower bound
and its dilates treat all ratios for which $\Delta<0$. This gives
a second proof of Theorem~\ref{main} using Lemma~\ref{hessian}
directly, without Proposition~\ref{comparison}. Here the measure
on radii has a general density and no atom. Section~\ref{sec:cutoff}
gives the more specific form~\eqref{typeII}.

\begin{proposition}\label{flow}
Under the assumptions of Theorem~\ref{support}, let $p\ne2$ and
suppose $F$ is smooth off zero and satisfies \eqref{strict}.
If $\Delta<0$ somewhere, write $\{\Delta<0\}=[-1,w_*)$.
There is a nonnegative locally integrable function $\varrho$ on
$[1,\infty)$ such that
\begin{equation}\label{flowsupport}
 h=g(-1)+q(-1)+q(-1)\det A+\int_1^\infty D_r(A)\varrho(r)\dd r
\end{equation}
lies below $F$ and touches it at some point of each ratio
$w\in[-1,w_*)$.
\end{proposition}
\begin{proof}
For $u\ge1$ solve
\begin{equation}\label{ode}
 u w'(u)=-J(w(u))/c(w(u)),\qquad w(1)=-1.
\end{equation}
The solution is increasing and has range $[-1,w_*)$. Indeed
\[
 \log u=\int_{-1}^{w(u)}\frac{c(x)}{-J(x)}\dd x ,
\]
where the integral diverges logarithmically at $w_*$ because
$J'(w_*)=p(\kappa-w_*)c(w_*)/(1-w_*)>0$.
With $w=w(u)$ set
\[
 Q(u)=u^{p-1}q(w),\qquad P(u)=u^p\big(g(w)-wq(w)\big).
\]
The tangent inequality gives $P(u)+vQ(u)\le f(u,v)$, with equality
at $v=z(u)=uw(u)$. We chose \eqref{ode} so that
\begin{equation}\label{contacts}
 Q'=u^{p-2}\lambda(w),\qquad P'=u^{p-1}b(w)=Q-uQ',
 \qquad P''=-uQ'' .
\end{equation}
These identities follow by differentiation using
\eqref{defb}--\eqref{deflambda}. To determine the sign, differentiate
$Q=f_v(u,z)$ and $P=f(u,z)-zQ$. We get
$Q'=f_{uv}+f_{vv}z'$ and $P'=f_u-zQ'$. Thus, for $u>1$,
\[
 (z-u)Q''=P''+zQ''
          =f_{uu}-\frac{(f_{uv}-Q')^2}{f_{vv}}>0.
\]
The right side is the Schur complement of $f_{vv}$ in the
Hessian of $f-\Lambda\,uv$ at $(u,z)$ with $\Lambda=Q'(u)$
held fixed. It is positive by Lemma~\ref{hessian}, since
$Q'=u^{p-2}\lambda(w)$ and the Hessian of $f$ scales by the
same factor $u^{p-2}$. As $z<u$, we have $Q''<0$.

For $0\le u\le1$ extend $P(u)=g(-1)+q(-1)$ and $Q(u)=q(-1)u$.
Both extensions are $C^1$ at $1$ by $b(-1)=0$ and \eqref{contacts}.
Since $(p-2)g(-1)>0$ by \eqref{signs} and
$q(-1)=-pg(-1)/2$, we have $Q(u)\le u^{p-1}q(-1)$ for $0<u<1$.
The minimum of $f(u,v)-vQ(u)$ is therefore attained at $v=-u$.
At this endpoint,
\[
 P(u)-uQ(u)=g(-1)\big[1-p/2+(p/2)u^2\big]\le g(-1)u^p.
\]
This is the tangent inequality at $1$ for
$x\mapsto g(-1)x^{p/2}$, which is convex in both exponent ranges
since $(p-2)g(-1)>0$. The comparison extends to zero by continuity.
Integrating \eqref{contacts} twice gives \eqref{flowsupport}
with $\varrho=-Q''$ for $u>1$ and no atom at $1$ by $C^1$ matching.
\end{proof}

The dilates $\rho^p h(A/\rho)$ preserve the comparison with $F$
and move a contact along its ray. Applying the same argument to the
reflected integrand treats the other possible failure of
\eqref{test}. The remaining interior ratios admit homogeneous
supports. By the disk inequality and Lemma~\ref{raycriterion},
all these supports are quasiconvex. This proves \eqref{qc} at
interior ratios. Continuity in the base matrix gives the endpoint
ratios and the origin. Finally \eqref{qc} passes to locally uniform
limits, so Lemma~\ref{approx} gives Theorem~\ref{main}.

\section{A limitation of the support theorem}\label{sec:obstruction}

The homogeneity assumption matters for the representation in
Theorem~\ref{support}. Even allowing all exponents at once, the
two types of supports and their positive sums need not suffice for
a smooth isotropic quasiconvex function. We refer to the unshifted
blocks $D_r$ and their reflections as centered blocks.

\begin{proposition}\label{separation}
There is a smooth isotropic $G:\M\to\R$ such that
$G-\epsilon|\cdot|^2$ is quasiconvex for some $\epsilon>0$ and, at
$A_0=\diag(1,-2/5)$,
\[
 \sup\{h(A_0):h\le G,\ h\in\mathcal H\}<G(A_0).
\]
Here $\mathcal H$ consists of finite linear combinations with
nonnegative coefficients of the functions in \eqref{typeI} and
\eqref{typeII} and their reflections, with arbitrary $p>1$ and $R>0$.
\end{proposition}
\begin{proof}
Consider the probability measure
\[
 \nu=\tfrac35\delta_0+\tfrac3{10}\delta_{\diag(2,-2)}
              +\tfrac1{10}\delta_{\diag(4,2)} .
\]
Its barycenter is $A_0$ and the expectations of $s,t,\det$ equal
their values $3/10,7/10,-2/5$ at $A_0$. We first show
$\int D_r\dd\nu\ge D_r(A_0)$ and the reflected inequality for
all $r>0$. For $r\le1$ use
\begin{equation}\label{diskshift}
 D_r=2rs-r^2-\det A+(r-u)_+(r-v).
\end{equation}
The last term is nonnegative and vanishes at $A_0$. The same
holds after reflection. For $r\ge1$ both values at $A_0$ vanish.
On $[1,2]$ the expectations of the original and reflected blocks
are, respectively,
\[
 \frac{2+3r-2r^2}{5},\qquad \frac{-2+7r-2r^2}{5}.
\]
Both quadratics are concave and nonnegative at the endpoints.
On $[2,4]$ only $(u,v)=(4,2)$ can contribute, giving
$(4-r)(r\mp2)/10\ge0$. Both expectations vanish above $4$.
Since $\nu$ preserves the determinant, the same Jensen inequalities
hold for $L_r$ and its reflection. Formulas
\eqref{rayhigh}--\eqref{raylow} and convexity of $u^2$ for $p=2$
therefore cover \eqref{typeI}. For \eqref{typeII} we use the
equalities for $s,t,\det$ and integrate the inequalities for the
blocks. Thus $\int h\dd\nu\ge h(A_0)$ for every $h\in\mathcal H$.

Now let $S_\theta z=e^{i\theta}\bar z$ and define
$G_0(A)=(2\pi)^{-1}\int_0^{2\pi}D_1(A+S_\theta)\dd\theta$.
Matrix translations preserve quasiconvexity, and the circular
average restores isotropy. Averaging \eqref{diskshift} yields
\[
 G_0=2s-\det A+\Psi(s,t),\qquad
 \Psi(s,t)=\frac1{2\pi}\int_0^{2\pi}
 \big((1-s)_+^2-|t+e^{i\theta}|^2\big)_+\dd\theta .
\]
The three atoms have $(s,t)=(0,0),(0,2),(3,1)$, where $\Psi=0$.
At $A_0$ the integrand in $\Psi$ is positive for
$|\theta-\pi|<\arccos(5/7)$. Hence
\[
 G_0(A_0)-\int G_0\dd\nu
 =\frac1{2\pi}\int_0^{2\pi}(-1-\tfrac75\cos\theta)_+\dd\theta
 =\frac{2\sqrt6/5-\arccos(5/7)}{\pi}>0 .
\]
Convolve $G_0$ with a compactly supported smooth radial probability
kernel of sufficiently small radius. This preserves quasiconvexity by
averaging translates, and it preserves isotropy by rotational invariance
of the kernel on $\R^4$. The strict gap persists by convergence at the
four matrices involved. Adding $\epsilon|A|^2$ reduces the gap by
$\epsilon(\int |A|^2\dd\nu-|A_0|^2)=81\epsilon/25$, so a sufficiently
small $\epsilon>0$ preserves the strict inequality. The resulting
$G$ has the stated properties since every $h\in\mathcal H$ below
$G$ satisfies $h(A_0)\le\int G\dd\nu$.
\end{proof}

Since $\nu$ has finite support, the Jensen inequality at $A_0$
is preserved under pointwise limits and finite-valued suprema.
Thus even these operations on the centered tests cannot recover
$G$. Since $\int G\dd\nu<G(A_0)$ for a quasiconvex $G$, the measure
$\nu$ fails the quasiconvex Jensen inequality. This separates the
centered tests from translated tests and leaves Morrey's question open.

\appendix
\section{The disk inequality}\label{app:disk}

The following theorem is due to Agazzi et al.~\cite[Theorem~1]{Ag}.
We give the disk case of their projection argument
\cite[Lemmas~3--4]{Ag}.

\begin{theorem}[Agazzi et al.~\cite{Ag}]\label{disk}
The function $L$ in \eqref{blocks} satisfies \eqref{qc} at every
$A\in\M$.
\end{theorem}

\begin{proof}
For a matrix $M$ put
\[
 x=(M_{11},M_{12}),\qquad y=(M_{22},-M_{21}).
\]
Then $x\cdot y=\det M$ and $|x+y|=2s$. Moreover $|v|\le|x|\le u$,
since $x$ is the first row of $M$. The identity
$\det M-(2s-1)=(1-u)(1-v)$ is nonnegative if $u\le1$ and nonpositive
if $u\ge1\ge v$. Hence
\[
 L(M)\ge |x+y|-1,\qquad
 L(M)\ge x\cdot y\quad\text{if }|x|\le1.
\]
Consequently
\begin{equation}\label{pointwise}
 L(M)\ge Z\cdot y+Z\cdot(x-Z)
 \quad\text{if } |Z|=1\ \text{or if } Z=x\text{ and }|x|\le1.
\end{equation}
At any mean matrix $A$ with $\|A\|_{\op}\ge1$ the first convex
lower bound gives \eqref{qc} directly.

Suppose $\|A\|_{\op}\le1$ and let $M=A+D\varphi$ in \eqref{qc}.
Now $x=a+D\eta$ where $a$ is the first row of $A$ and
$\eta=\varphi_1$, while $\operatorname{div}y=0$. Project $\eta$ in
$L^2(\T)$ onto
\[
 \mathcal C=\{\zeta\in W^{1,\infty}(\T): |a+D\zeta|\le1
                                  \text{ a.e.}\}.
\]
This convex set contains zero. If $\zeta_j\in\mathcal C$ converges
in $L^2$, the gradients are bounded in $L^\infty$ by $1+|a|$.
Along a subsequence they converge weakly-$*$ in $L^\infty$
to the gradient of the limit. The limit has a Lipschitz representative
and the constraint passes to it by weak-$*$ closedness of the unit ball. Thus $\mathcal C$ is closed in $L^2$.
Denote the projection by $\zeta$, put $Z=a+D\zeta$ and
$e=\eta-\zeta$, and use the continuous representatives of $\zeta$
and $e$. The projection inequality reads
\begin{equation}\label{project}
 \int_{\T} e(\chi-\zeta)\le0
 \qquad(\chi\in\mathcal C).
\end{equation}

On $\{e=0\}$, $Z=x$ almost everywhere by locality of the gradient,
and then $|x|\le1$.
On $\{e\ne0\}$ we claim $|Z|=1$ almost everywhere. In a local chart
write $\mathcal U(\tau)=a\cdot\tau+\zeta(\tau)$. It is $1$-Lipschitz on balls,
so $|D\mathcal U|\le1$ at every point of differentiability, and $D\mathcal U=Z$
almost everywhere. If $\mathcal U$ is differentiable at
$\tau_0$, $|D\mathcal U(\tau_0)|<1$ and $e(\tau_0)>0$, take a small ball about
$\tau_0$ where $e>0$. By differentiability, on the sphere of
sufficiently small radius $r$,
\[
 \mathcal U(\tau)>\mathcal U(\tau_0)-r+\epsilon
 \quad\text{for }0<\epsilon<\tfrac12(1-|D\mathcal U(\tau_0)|)r .
\]
Replacing $\mathcal U$ inside the ball by its maximum with
$\mathcal U(\tau_0)+\epsilon-|\tau-\tau_0|$ gives an admissible
variation $\chi\ge\zeta$, with $\chi>\zeta$ near $\tau_0$. Then
$\int_{\T}e(\chi-\zeta)>0$, contradicting \eqref{project}. For
$e(\tau_0)<0$ use the minimum with the opposite cone. The claim
follows by Rademacher's theorem.

Finally $\zeta(\cdot\pm h)\in\mathcal C$ by translation invariance.
Use both translates in \eqref{project} and add. Writing
$\delta_h e=e(\cdot+h)-e$, we obtain
\[
 0\ge\int_{\T}e\big(\zeta(\cdot+h)+\zeta(\cdot-h)-2\zeta\big)
   =-\int_{\T}\delta_h e\,\delta_h\zeta .
\]
Divide by $|h|^2$, pass to the limit along each coordinate direction
by $L^2$ convergence of difference quotients and sum. Since
$\int_{\T}De=0$, this gives
\[
 \int_{\T} Z\cdot(x-Z)=\int_{\T} D\zeta\cdot De\ge0.
\]
Integration of \eqref{pointwise}, which applies almost everywhere by
the two previous paragraphs, gives $\int_{\T}L(M)\ge\int_{\T}Z\cdot y$.
Since $\operatorname{div}y=0$ and $\zeta$ is periodic,
$\int_{\T}D\zeta\cdot y=0$. Therefore
$\int_{\T}L(M)\ge a\cdot\int_{\T}y=\det A=L(A)$.
\end{proof}

\section*{Acknowledgments}

This work was supported in part by a grant of access to OpenAI models
through the \mbox{ChatGPT} for Academic Researchers program.

\end{document}